\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=164mm,top=23mm,bottom=23mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.65em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={The dimensions of countably many linear sumsets},pdfsubject={Real coefficients, Fourier dimension and independent blocks}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\hypersetup{bookmarksdepth=2}
\newcommand{\di}{\dim_{\mathrm H}}
\newcommand{\dimF}{\dim_{\mathrm{F}}}
\newcommand{\ddim}{\underline{\dim}_{\mathrm H}}
\newcommand{\udim}{\overline{\dim}_{\mathrm H}}
\newcommand{\HH}{\mathcal H}
\newcommand{\ind}{\mathbf 1}
\newcommand{\row}{\mathcal R}
\newcommand{\sumim}{\mathsf S}
\newcommand{\wh}{\widehat}
\newcommand{\ub}{\overline{\dim}_{\mathrm B}}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)},pdftitle={The dimensions of countably many linear sumsets}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}The dimensions of countably many linear sumsets\par}
\medskip
{\large Real coefficients, Fourier dimension and independent blocks\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
Let $K$ range over compact sets of real numbers. Which Hausdorff
dimensions can one prescribe simultaneously for countably many sets
$a_1 K+\dots+a_r K$, with arbitrary real coefficients and any finite
numbers of summands?

There is just one rule. Identifying variables, fixing others and
rescaling the result cannot increase the prescribed dimension.
For example, apart from $t\leftrightarrow 1/t$, the dimensions of
$K+tK$ at countably many nonzero slopes can be chosen independently
between $\dim_{\mathrm H} K$ and one. Every sum of dimension one
with at least two nonzero terms can be made to contain an interval.

We allow a different compact set in each position, with repetitions.
Prescribing also the Fourier dimension of each set adds a cost for
the fixed positions. We determine that cost and the least possible
dimensions seen by independent blocks of random variables.
One family attains all the minima at once. Without the Fourier data
we also prescribe zero or infinite measure for gauges of the given
orders below one and zero length or intervals at dimension one.

Two constructions enter the sufficiency proof. A finite set of
digits has controlled concentration at every intermediate scale,
while all prescribed linear combinations are small at the final
scale. We obtain the digits from boxes of monomials, stopping at
the first suitable covering number. We then split a common real
parameter among several coordinates. On a long block we can cancel
each contribution except those forced by identification of variables.
\end{abstract}

\tableofcontents
\clearpage
\section{The rule for linear sumsets}\label{sec:rule}

Here and below $aK$ denotes scalar multiplication. Each occurrence
of a set in a Minkowski sum supplies a separate variable. For a row
$v=(v_1,\ldots,v_r)$ of nonzero real numbers put
\[
        \sumim_v(K)=\{v_1x_1+\cdots+v_rx_r:x_1,\ldots,x_r\in K\}.
\]
One may always drop zero entries. Write $v\preceq w$ if there exist
pairwise disjoint sets of positions $I_1,\ldots,I_r$ of $w$ and
$c\in\R\setminus\{0\}$ such that
\begin{equation}\label{eq:witness}
                   \sum_{j\in I_l} w_j=c v_l
                    \qquad(1\le l\le r).
\end{equation}
In particular the sets $I_l$ are nonempty. Unused positions are allowed.
Taking all the $x_j$ in $I_l$ equal and fixing the remaining variables
puts a translate of $c\sumim_v(K)$ inside $\sumim_w(K)$.

\begin{theorem}\label{thm:main}
Let $\row$ be a countable collection of finite nonempty real rows
with nonzero entries. A function $d:\row\to[0,1]$ is of the form
\[
                       d(v)=\di\sumim_v(K)
             \quad(v\in\row)
\]
for a nonempty compact $K\subset[0,1]$ if and only if
\begin{equation}\label{eq:order}
             v,w\in\row,\quad v\preceq w
                 \quad\Longrightarrow\quad d(v)\le d(w).
\end{equation}
One can take $K$ perfect and nowhere dense. Every row with two or
more entries and $d(v)=1$ can simultaneously be made to give a set
containing a nondegenerate interval.
\end{theorem}

If one wants an interval also for a singleton of dimension one,
then all the prescribed values must be one. A closed interval for
$K$ suffices in that case. Even in that case one can instead impose
Fourier dimension zero on $K$ and retain all the intervals for
nonsingletons.

\begin{example}[Slopes]\label{ex:slopes}
Take a countable $T\subset\R\setminus\{0\}$ and $0\le a\le1$.
A prescription
\[
             \di K=a,\qquad \di(K+tK)=b_t\quad(t\in T)
\]
is feasible precisely when $a\le b_t\le1$ and $b_t=b_{1/t}$
whenever both are prescribed. Indeed a witness between two rows
of length two has to be a permutation, up to scaling.
Thus $K+K$ can contain an interval while $K+tK$ has dimension zero
for every $t$ in a prescribed countable family avoiding $1$,
including $t=-1$. More generally, at any fixed length, distinct rows
modulo scaling and permutations are incomparable.
\end{example}

\begin{example}[An implication between different lengths]\label{ex:group}
The row $(1,-1)$ embeds in $(1,1,-2)$ by grouping the first two
positions. The row $(1,1)$ embeds there too, by discarding the
last position. The larger sum must have dimension at least the
larger of the two prescribed dimensions. Theorem~\ref{thm:main}
allows equality even if further rows are specified, as long as
\eqref{eq:order} holds for the enlarged list.
\end{example}

\subsection{Relation to earlier results}

For rows of ones condition \eqref{eq:order} is ordinary monotonicity.
K\"orner \cite[Theorems 1.2 and 1.3]{Korner} and Schmeling and Shmerkin \cite{SS} studied the
prescription of dimensions for repeated sums. In particular
\cite[Theorem 1]{SS} gives every nondecreasing sequence of Hausdorff
dimensions, with simultaneous box dimension results and an interval
when the Hausdorff dimension reaches one. Gorodetski, Luna and Wood
\cite[Theorems 2 and 6]{GLW} obtain a full interval at a prescribed
number of summands starting with a set of zero logarithmic capacity
or zero measure for a prescribed gauge. We use none of these existence
theorems. The issue here is which comparisons between \emph{different
coefficient patterns} survive at the Hausdorff scale.

In discrete additive combinatorics one can compare differently
weighted sums by covering arguments. We use one such argument
in Lemma~\ref{lem:triangle}. It will apply on a single scale.
A crucial freedom in the construction is to choose a different
sequence of scales for each requested upper bound. Even for a fixed
row this sequence may depend on the pattern of coincidences among
the parameters representing its inputs.

\subsection{Why the list is countable}

If $\di(K+tK)=0$ on a dense set of slopes, it holds on a dense
$G_\delta$ of slopes. For fixed $s>0$, the condition
$\HH^s(K+tK)=0$ can be tested by finite open covers of arbitrarily
small diameter and cost. Each strict finite test is open in $t$.
Thus, for example, the prescription of zero on the nonzero rationals
and one on the irrationals passes the pairwise tests with $\di K=0$,
but is impossible.

\section{Colors, Fourier dimension and independence}\label{sec:color}

Fix a countable set of colors $\mathcal I$. Each position of a row
has a color in $\mathcal I$. For a row $w$ write $J_w$ for its set
of positions and $i(j)$ for the color at $j$, with the row understood.
The notation for a family $\mathcal K=(K_i)_{i\in\mathcal I}$ is
\[
              \sumim_w(\mathcal K)=\sum_{j\in J_w} w_j K_{i(j)}.
\]
A witness for $v\preceq w$ must now use only positions of the
appropriate color in each $I_l$. Include the empty row $0$,
with $\sumim_0=\{0\}$ and $d(0)=0$. It embeds in every row,
using no positions.

\subsection{Fourier data}

We use $\wh\mu(\xi)=\int \exp(-2\pi i \xi x)\dd\mu(x)$ at real
frequencies. The Fourier dimension $\dimF E$ of a nonempty compact
subset of the line is the supremum of $f\in[0,1]$ for which
some probability on $E$ has $\wh\mu(\xi)=O(|\xi|^{-f/2})$.
Given $f_i\in[0,1]$, write
\[
               F_w(R)=\sum_{j\in R}f_{i(j)}\quad(R\subset J_w).
\]
For every witness \eqref{eq:witness} let $R$ be its unused positions.
The rule with Fourier data is
\begin{equation}\label{eq:fourrule}
             d(w)\ \ge\ \min\{1,d(v)+F_w(R)\}.
\end{equation}
This includes $v=0$. We impose the rule for \emph{every} witness.

\begin{theorem}\label{thm:color}
For a countable list $\row$ of colored rows including $0$,
$d:\row\to[0,1]$ with $d(0)=0$, and given $f_i\in[0,1]$,
condition \eqref{eq:fourrule} is necessary and sufficient for
nonempty compact sets $K_i\subset[0,1]$ satisfying
\[
   \dimF K_i=f_i,\qquad \di\sumim_v(\mathcal K)=d(v)
                                      \quad(v\in\row).
\]
They can be chosen perfect. Every prescribed sum of dimension one
using at least two positions can simultaneously contain an interval.
For each $i$ there is a probability $\mu_i$ with support $K_i$ and
$\wh\mu_i(\xi)=o(|\xi|^{-f_i/2})$. When $f_i=0$ one may prescribe
$\wh\mu_i(\xi)=o(\Psi_i(|\xi|))$ for any given positive nonincreasing
function $\Psi_i$ on $[1,\infty)$ with
$\log(1/\Psi_i(t))=o(\log t)$.
\end{theorem}

For $f_i=0$ the rule reduces to \eqref{eq:order}. A compact
set of Fourier dimension zero has empty interior since any open
interval supports a smooth probability density. Thus
Theorem~\ref{thm:color} implies Theorem~\ref{thm:main}.

\begin{example}
Given $\dimF K=f$ and $\di K=a$, with $0\le f\le a\le1$,
the only change in Example~\ref{ex:slopes} is that $b_t$ must now
be at least $\min(1,a+f)$. In particular a prescribed jump in
dimension between two slopes is possible as long as it respects
this lower bound and the reciprocal symmetry.
\end{example}

\subsection{Filling in subrows}\label{sec:extension}

For any further row $w$ put
\begin{equation}\label{eq:ext}
 d_*(w)=\sup_{\substack{v\in\row\\ v\preceq w}}
             \min\{1,d(v)+F_w(R)\},
\end{equation}
where the supremum ranges over witnesses, including the empty one.
On $\row$ this gives $d$ by \eqref{eq:fourrule} and the identity
witness. It is the pointwise least extension satisfying the rule.
Indeed, for $v\preceq w\preceq z$, take in $z$ the unions of the
groups corresponding to the positions used together in $w$.
Scalars multiply. For every unused position in $w$, at least one
position of the same color is now unused in $z$, in addition to all
the originally unused positions of $z$. This pays the sum of the
two unused costs, with truncation at one. Taking the supremum gives
\eqref{eq:fourrule} for the extension. This argument uses no
attainment of the supremum.

We enlarge the list using \eqref{eq:ext} to include all singletons
of coefficient one and all subrows of listed rows. Any other
countable enlargement, closed under taking subrows, is possible.
We continue to write $d$ for this enlarged prescription.

\subsection{What independent blocks can see}

For a Borel probability $\nu$ on a Euclidean space put
\[
   \ddim\nu=\inf_{\nu(E)>0}\di E,\qquad
   \udim\nu=\inf_{\nu(E)=1}\di E
\]
with Borel $E$. For a partition $\mathcal B$ of $J_w$, require that
the vectors $(X_j)_{j\in B}$, $B\in\mathcal B$, be independent.
Within each block the probability may be arbitrary, subject to
$X_j\in K_{i(j)}$. Write $\nu_w$ for the law of $\sum_jw_jX_j$
and $w_B$ for restriction to $B$. For nonempty $w$ set
\begin{equation}\label{eq:blockrate}
       D(w,\mathcal B)=
           \min\left\{1,\max_{B\in\mathcal B}
            \big(d(w_B)+F_w(J_w\setminus B)\big)\right\}.
\end{equation}

\begin{theorem}\label{thm:ind}
In any realization of the original data in Theorem~\ref{thm:color},
for every nonempty row and partition in the enlarged problem,
\[
             \sup\ddim\nu_w\ \ge\ D(w,\mathcal B).
\]
The sets in that theorem can simultaneously realize the enlarged
data and satisfy
\begin{equation}\label{eq:min}
         \max\ddim\nu_w=\max\udim\nu_w=D(w,\mathcal B)
\end{equation}
for all these rows and partitions. In each case one choice of laws
attains both maxima.
\end{theorem}

This is a minimum over realizing sets of a maximum over probability
laws. For instance, take one color, $\di K=\dimF K=0$, and fix
$k\ge2$. Give the rows of ones dimension zero below length $k$ and
one thereafter. Then the $k$-fold sum can contain an interval
while every finite sum of independent $K$-valued variables is
concentrated on a set of dimension zero. Even arbitrary dependence
inside blocks of size less than $k$ is allowed. A single
$K$ works for all these statements.

\subsection{Proof of the necessary bounds}\label{sec:necessity}

We recall the energy argument, including the distinction between
the two dimensions of a probability.

\begin{lemma}\label{lem:energy}
Let $\nu$ be a compactly supported probability with $\ddim\nu\ge a$.
If the compactly supported probabilities $\rho_j$ have Fourier decay exponents
arbitrarily close to $b_j\in[0,1]$ for the same measures, in the
sense that
$|\wh\rho_j(\xi)|=O_\eta((1+|\xi|)^{-(b_j-\eta)/2})$
for each $\eta>0$, then
\[
           \ddim(\nu*\rho_1*\cdots*\rho_p)
                         \ge\min(1,a+\textstyle\sum_j b_j).
\]
\end{lemma}
\begin{proof}
Take $0<t<1$ strictly below the asserted bound and exponents with
sum $b$ sufficiently close to $\sum b_j$ from below, allowing zero.
If $t<b$, use $|\wh\nu|\le1$ in the Fourier formula for
$t$-energy \cite[Theorem 3.10]{Mattila}. The tail is bounded by a
constant times $\int_1^\infty r^{t-1-b}\dd r$.
Otherwise choose $t-b<u<v<a$. Up to a null set, $\nu$ is the
union of countably many restrictions with an upper $v$-power ball
bound. Indeed the points where $\nu(B(x,r))>r^v$ for arbitrarily
small $r$ have Hausdorff dimension at most $v$ by the disjoint
ball covering lemma. On the rest make the starting radius uniform.
For balls centered outside a restriction use twice the radius.
Each restriction has finite $u$-energy. Its convolution has finite
$t$-energy since $r^{t-1-b}\le r^{u-1}$ for $r\ge1$.
A measure of finite $t$-energy gives no mass to sets of dimension
less than $t$. The countable decomposition gives the claim.
\end{proof}

Apply this to a near-optimal Frostman probability on $\sumim_v$,
scaled by the scalar in the witness, and probabilities with
near-optimal exponents on the unused sets, dilated by their
coefficients. When $d(v)=0$ use a point mass. This proves
\eqref{eq:fourrule}. Similarly choose one block in
\eqref{eq:blockrate} and a near-optimal Frostman probability on its
sumset, which has dimension at least $d(w_B)$ by \eqref{eq:ext}.
It lifts to an admissible block probability. For example, cover
the compact input by a tree of nested finite closed covers of
diameters tending to zero. At each step take the first child whose
image still contains the requested sum. These are Borel choices
by compactness. Use all positions outside the block independently.
Letting the losses tend to zero proves the universal lower bound
in Theorem~\ref{thm:ind}.

\section{A finite set of digits for arbitrary weights}\label{sec:digit}

Use base two logarithms. Write $N_\delta(E)$ for the number of
half-open grid intervals of length $\delta$ meeting $E$. We can
replace it up to constants by an interval covering number or the
size of a maximal $c\delta$-separated subset for any fixed $c>0$.
We will use this freedom for bounded changes of scale and translation.

\begin{lemma}[One long digit]\label{lem:digit}
Let $A\subset\R$ be finite, $r\ge1$, $0<s<1$ and $\eps>0$.
There is $C<\infty$ such that for arbitrarily large integers $b$
there exists a nonempty set
$D\subset 2^{-b}\Z\cap[0,1)$ with the following properties.
\begin{enumerate}
\item For $0\le t\le b$ integral and $I$ any interval of length $2^{-t}$,
\begin{equation}\label{eq:digitmass}
                 \#(D\cap I)\le C\,2^{-st}\# D .
\end{equation}
\item For all $1\le l\le r$ and $c_1,\ldots,c_l\in A$,
\begin{equation}\label{eq:digitsums}
        N_{2^{-b}}(c_1D+\cdots+c_lD)\le 2^{(s+\eps)b}.
\end{equation}
\end{enumerate}
The constant $C$ is fixed before $b$ is chosen.
\end{lemma}

The sum bound is at the final resolution of the digit.
A bound for its exact cardinality could be much more expensive.
We will use each digit as one whole block and make the preceding
history short compared with that block. This is why
\eqref{eq:digitmass} must include \emph{all} intermediate resolutions.

\subsection{Covering the faces of a box}

\begin{lemma}[Triangle inequality at one scale]\label{lem:triangle}
For nonempty finite sets of real numbers,
\[
          N_\delta(X-Z)N_\delta(Y)
           \lesssim N_\delta(X-Y)N_\delta(Y-Z).
\]
Consequently, if $B=-B$ and $B+B$ is covered by $H$ translates of $B$,
\begin{equation}\label{eq:cross}
 N_\delta(A+B+C) N_\delta(B)
      \lesssim H\, N_\delta(A+B)N_\delta(B+C).
\end{equation}
\end{lemma}
\begin{proof}
This is the usual Ruzsa injection at resolution $\delta$.
Take maximal $3\delta$-separated points of $X-Z$, with one fixed
representation $x-z$ per point. Pair each with every point of a
maximal $2\delta$-separated subset of $Y$. Record the grid intervals
of $x-y$ and $y-z$. The pair of intervals determines $x-z$ to
within $2\delta$, hence exactly among the selected differences.
This fixes $x$ and $z$ and then determines $y$.
Use $X=A+B$, $Y=-B$ and $Z=-C$ to get \eqref{eq:cross}.
\end{proof}

List the nonzero weights as $a_1,\ldots,a_p$, adjoining $1$ if
necessary to have $p\ge1$. Let $L$ be a positive integer.
For an integer $M\ge2$ and $0\le l_i\le L+1$, form
\begin{equation}\label{eq:box}
   E(\boldsymbol l)=
        \lambda\sum_{0\le\alpha_i<l_i}
          a^\alpha\,\frac{\{-M,\ldots,M\}}{M},
      \qquad a^\alpha=\prod_{i=1}^p a_i^{\alpha_i}.
\end{equation}
Take the empty sum to be $\{0\}$. Choose $\lambda>0$, depending
only on the weights and $L$, small enough to have all the boxes in
$[-1/4,1/4]$. Coincidences or dependencies among the generators are
allowed.

\begin{lemma}\label{lem:face}
With $f(\boldsymbol l)=\log N_\delta(E(\boldsymbol l))$,
\begin{equation}\label{eq:faces}
         f(L+1,\ldots,L+1)
        \le (1+1/L)^p f(L,\ldots,L)+O_{A,L}(1)
\end{equation}
uniformly in $M$ and $\delta$.
\end{lemma}
\begin{proof}
Vary just one side length, say the $i$th. Write $g(l)$ for the
resulting function. Split the side of length $l+1$ into its
first layer, middle $l-1$ layers and last layer. Denote their
respective contributions in \eqref{eq:box} by $A',B,C'$.
The middle sum satisfies $B=-B$, and $B+B$ is covered by at most
$2^{(L+1)^p}$ translates of $B$, by splitting each doubled integer
range in two. The two boxes of length $l$ are copies of each
other scaled by $a_i$. The middle box is the box of length
$l-1$ scaled by the same factor. Since $a_i\ne0$ is fixed,
Lemma~\ref{lem:triangle} gives
\[
         g(l+1)+g(l-1)\le 2g(l)+O_{A,L}(1)
                   \qquad(1\le l\le L).
\]
The sequence starts at $g(0)=0$. Each successive difference is
at most the preceding one plus the displayed error. Comparing the
last to the average of the preceding $L$ differences gives
$g(L+1)\le(1+1/L)g(L)+O_{A,L}(1)$. Increase the sides one at a
time to obtain \eqref{eq:faces}.
\end{proof}

\subsection{Stopping at the first crossing}

\begin{proof}[Proof of Lemma~\ref{lem:digit}]
Choose $L$ so that $(1+1/L)^p s<s+\eps/2$.
Put $E=E(L,\ldots,L)$, $E^+=E(L+1,\ldots,L+1)$.
The constant monomial supplies an arithmetic progression from
$-\lambda$ to $\lambda$ of step $\lambda/M$. In particular,
\[
          N_{2^{-t}}(E)\gtrsim_{A,L} 2^t
             \qquad(0\le t\le\lceil\log M\rceil).
\]
Let $b$ be the \emph{first} integer at or after $\lceil\log M\rceil$
with
\[
                          N_{2^{-b}}(E)\le 2^{sb}.
\]
It exists by finiteness of $E$ and tends to infinity with $M$.
For large $M$ the starting scale does not pass the test. By minimality,
using monotonicity at the last step, we have
\begin{equation}\label{eq:allcover}
            N_{2^{-t}}(E)\gtrsim_{A,L} 2^{st}
                        \qquad(0\le t\le b).
\end{equation}
The first crossing avoids any need to estimate gaps between distinct
values of polynomials in the coefficients.

Set $\delta=2^{-b}$. Take $D_0$ maximal $4\delta$-separated in $E$.
For an interval $I$ of length $R=2^{-t}\ge\delta$, translate $D_0\cap I$
by every point of a maximal $4R$-separated subset of $E$.
The resulting points are $\delta$-separated in $E+E$. This last
set is covered by a bounded number of translates of $E$, with
bound independent of $M$. Therefore
\[
       \#(D_0\cap I)\,N_R(E)\lesssim_{A,L} N_\delta(E)
                             \lesssim \# D_0.
\]
Now \eqref{eq:allcover} gives the required local estimate.
Translate $D_0$ by $1/2$ and round down to the $\delta$-grid.
No points coalesce, and enlarging $I$ by $2\delta$ costs a
constant in \eqref{eq:digitmass}.

Multiplying by a nonzero weight increments one exponent by one.
Thus any sum of at most $r$ weighted copies of $E$ is covered by a
bounded number of translates of $E^+$. Indeed each monomial
in the displayed representation has an integer range enlarged at
most $r$-fold, and there are at most $(L+1)^p$ monomials.
By Lemma~\ref{lem:face},
\[
        N_\delta(E^+)\lesssim_{A,L}2^{(1+1/L)^p s b}.
\]
The translations and the rounding errors $O_{A,r}(\delta)$ cost
a bounded factor. For large $M$ this proves \eqref{eq:digitsums}.
\end{proof}

When $s=0$ we can use $D=\{0\}$. Unrestricted binary words are
used when no sum bound is needed.

\section{Splitting a parameter among the summands}\label{sec:sources}

We first construct compact sets $C_i$ containing zero.
The following are the properties needed before the Fourier
construction. All bounds hold for the enlarged row list.

\begin{proposition}\label{prop:core}
One can arrange the following simultaneously.
\begin{enumerate}
\item For every nonempty row $v$ there is a joint probability in
the required colors on the $C_i$ for which the $v$-sum law has
lower Hausdorff dimension at least $d(v)$. If $v$ has at least
two positions and $d(v)=1$, its sumset contains an interval.
\item For each $w$, $\di\sumim_w(\mathcal C)\le d(w)$.
For any partition $\mathcal B$ of a nonempty $w$, every choice of
independent blocks in the $C_i$ gives
\begin{equation}\label{eq:coreblock}
                      \udim \nu_w\le\max_{B\in\mathcal B}d(w_B).
\end{equation}
\item Each $C_i$ is a countable union of compact sets of dimension
zero and compact sets on which no probability has Fourier
transform tending to zero.
\end{enumerate}
\end{proposition}

\subsection{Source rows and output coordinates}

Enumerate the nonempty rows by distinct positive integers $a$ and
denote them by $v^a$ with lengths $r_a$. For each $a$ we specify
a compact set $Z_a$ of binary streams and $r_a$ continuous functions
on $Z_a$. Both binary names may be used at a dyadic boundary.
Write $[z]=\sum_{i\ge1}z_i 2^{-i}$. The functions will satisfy
\begin{equation}\label{eq:recover}
            v^a\cdot f^a(z)=[z],\qquad
              f^a=(f^a_1,\ldots,f^a_{r_a}).
\end{equation}

Choose a fixed default vector $p^a$ with $v^a\cdot p^a=1$.
Use one division of the positive digit positions into finite
consecutive blocks $(m,n]$ for all sources, starting at $m=0$.
On a block choose an allocation $p=p^a_{m,n}$ as a function of
the first $m$ input bits with $v^a\cdot p=1$. Its contribution to
$f^a$ is
\[
                     p\,2^{-m}[z_{m+1}\dots z_n],
\]
where a finite word is padded by zeros. We sum all contributions.
A nondefault allocation is made only with $\|p\|_\infty\le m$.
Consequently the series converges uniformly, \eqref{eq:recover}
holds, and the tail after a block ending at $n$ is bounded by
$O((1+\|p^a\|_\infty+n)2^{-n})$. These estimates follow by bounding
the coefficient of bit $l$ by $\|p^a\|_\infty+l$.

Insert each compact set
\begin{equation}\label{eq:corepiece}
               \rho_a f^a_i(Z_a),\qquad
          \rho_a=2^{-a}/(1+\|p^a\|_\infty),
\end{equation}
in the color of position $i$ of $v^a$, and include zero in every
color. These unions $C_i$ are compact since the sizes and distances
to zero of all the pieces tend to zero with $a$.
A label means the pair $(a,z)$, where streams are compared digit by digit.

\subsection{Cancellation for a fixed pattern}\label{sec:cancel}

Fix an output row $w$ and a partition $\mathcal B$. For the
moment consider representations of all its inputs by
\eqref{eq:corepiece} in which any repeated label occurs within one
block of $\mathcal B$. Partition the positions by equality of
labels. For a class $S$ with source $a$ and used branch indices
$\iota(j)$, define its effective row by
\begin{equation}\label{eq:effective}
            u_i=\rho_a\sum_{\substack{j\in S\\\iota(j)=i}}w_j
                  \quad(1\le i\le r_a).
\end{equation}
In this formula $\iota(j)$ indexes a branch of that source and its
color must be the color of $j$. On a digit block with allocation
$p$ the coefficient of the common block value is $u\cdot p$.

If $u$ is not proportional to $v^a$, choose $p$ so that
\begin{equation}\label{eq:cancel}
                   v^a\cdot p=1,\qquad u\cdot p=0.
\end{equation}
Two positions with a nonzero two-by-two determinant suffice.
If $u=0$, the default allocation works. The remaining case is
\begin{equation}\label{eq:survive}
                 u=c v^a,\qquad c\ne0.
\end{equation}
Now the coefficient is $c$ for \emph{every} allocation.
In the block $B$ containing $S$, the branch fibers in
\eqref{eq:effective} give a witness $v^a\preceq w_B$ with scalar
$c/\rho_a$. Each fiber is nonempty. Hence
\begin{equation}\label{eq:test}
           d(v^a)\le d(w_B)\le s,\qquad
                     s=\max_{B'\in\mathcal B}d(w_{B'}).
\end{equation}
This is the step which matches the algebraic rule to the
construction.

The discrete data above, together with finite prefixes separating
different streams in each source, form a test. More precisely, fix
the row, partition, classes, sources, branches, and a distinct
binary word of a common finite length for each distinct label
within each source. Restrict to labels extending those words.
There are countably many tests. Every tuple under consideration
fits one since there are finitely many distinct streams.
On one sufficiently late digit block we can enforce all the
allocations of a test at once, by reading the separating prefixes
and using the default elsewhere. If $s=1$ no test is needed.

\begin{example}\label{ex:cancel}
Suppose $v=(1,1)$ is to fill an interval but $w=(1,-1)$ is
to have dimension zero. If one label supplies the two different
branches, \eqref{eq:cancel} uses $p=(1/2,1/2)$. If the two labels
are different, assign each label's entire digit to its unused
branch. The case of one label supplying the same branch twice
cancels without changing the allocation. Keeping both branches
of a label to form $v$ recovers its whole binary expansion
throughout these changes.
\end{example}

\subsection{Scheduling the blocks}

Arrange all tests with $s<1$ in a sequence in which each occurs
infinitely often, interleaving the two kinds of auxiliary steps below.
Number the steps by $h$ tending to infinity. The following rules
determine the possible binary words in each block. For each source
all choices on different blocks are allowed independently.

\begin{enumerate}
\item At an ordinary test, take the finite collection of surviving
scalars $c$ in \eqref{eq:survive}. Apply Lemma~\ref{lem:digit} with
those weights, $r=\#J_w$ and error $1/h$, or use the one-point
digit for $s=0$. For every source with $d(v^a)\le s$ take the
same set of allowed words, namely the length $b$ binary names of
$D$ using terminating expansions. The choices themselves are free
to differ. All other sources use all $2^b$ words. Use the test
allocations on the designated prefixes.
\item For each source of length at least two and each one of
its coordinates, schedule arbitrarily late steps assigning zero
to that coordinate throughout the block, for all labels of this
source. Use some other coordinate to satisfy $v^a\cdot p=1$.
All words are free.
\item At infinitely many steps require all singleton sources
to have $h$ successive zero bits, with all other words free.
\end{enumerate}

Use the default allocations whenever no other assignment is made.
If there are no steps of a given kind, omit them.
Before step $h$ insert an unrestricted block of sufficient length
with the default allocations. This fixes the starting depth $m_h$
of the step. Require it to exceed all necessary prefix lengths,
the norms of all special allocations and $h^2$. Also require
\begin{equation}\label{eq:cost}
        \sum_{l\le h}(\log C_l+l+1)\le m_h/h ,
\end{equation}
where $C_l\ge1$ is the mass bound in Lemma~\ref{lem:digit} or one
for the other steps. This is possible since $C_h$ is known before
the length $b_h$ is chosen. For steps (i) and (ii) take
$b_h\ge h m_h$. For (iii) take $b_h=h$. Write $n_h=m_h+b_h$.
The resulting stream spaces $Z_a$ are compact products of finite
nonempty alphabets.

\subsection{Lower bounds}

Give the words of every block of a fixed source their uniform
distribution and take the product over blocks. For $d_a=d(v^a)$
every prefix of length $N$ has probability at most
\begin{equation}\label{eq:lowercode}
                              2^{-d_a N+o(N)}.
\end{equation}
Indeed an unrestricted bit has cost one in negative logarithm.
In a digit of rate $s\ge d_a$, the first $t$ bits have cost at least
$d_a t-\log C_h$ by \eqref{eq:digitmass}. The forced zeros lose
at most $h$ bits. Multiplying the estimates and applying
\eqref{eq:cost} gives \eqref{eq:lowercode} even within a block.
In an unrestricted block one keeps only the losses from earlier
steps. Any real interval of length $2^{-N}$ meets at most three
closed intervals of that level, so the same bound up to a constant
holds for the distribution of $[z]$.

Use \eqref{eq:corepiece} with this common $z$ in the row $v^a$.
By \eqref{eq:recover} the result is $\rho_a[z]$.
This proves Proposition~\ref{prop:core}(i) by the mass distribution
principle. When $d_a=1$ and $r_a\ge2$, none of the steps restricts
the input words for that source, so the whole interval
$[0,\rho_a]$ occurs.

\subsection{Upper bounds for fixed coincidences}\label{sec:upper}

Consider tuples fitting one fixed test with $s<1$.
Put $r=\#J_w$. At any occurrence $h$ the initial $m=m_h$ bits of all streams give
at most $2^{rm}$ possible histories. For each history all new
contributions except those of \eqref{eq:survive} cancel. The sum of
the surviving contributions belongs to
\[
                         2^{-m}(c_1D+\cdots+c_lD),
\]
or is zero when there are none. These $l$ weights, including
multiplicities, are exactly among those used in the digit lemma.
The tail after $n=n_h$ contributes $O((1+n)2^{-n})$, with a
constant depending only on the fixed sources and coefficients.
It follows that the set of sums in this test has a cover by at most
\begin{equation}\label{eq:cover}
              O(1+n)\, 2^{rm+(s+1/h)b_h}
\end{equation}
intervals of length $2^{-n}$. Since the same test recurs with
$m/n\to0$, this is an upper bound of $s$ for its Hausdorff
dimension. One may take a Borel hull of that dimension by using
the countable covers just obtained.

Take a countable union over tests, allowing different sources,
branches, equality patterns and separating prefixes. We conclude that
all sums represented with no label shared between two blocks
are in one Borel set of dimension at most $\max_B d(w_B)$.
The case $s=1$ is automatic. If some positions are fixed at zero,
apply the same argument to the subrow after deleting them, discarding
empty blocks. A subrow embeds in the original row by the identity
on its retained positions, so the upper bound can only decrease.
The entirely empty sum is a point. With one block this proves
Proposition~\ref{prop:core}(ii) for the support.

\subsection{Independent blocks and atoms}

Select a Borel representation of each point of $C_i$.
Use the distinguished constant for zero, otherwise the first
compact piece containing the point. Within that piece take at
each digit the least bit with a continuation representing this point.
All these choices are Borel because the images of prefix cylinders
are compact. The choices require no injectivity of any single
coordinate function.

If two coordinates are in different independent blocks, their
selected labels are independent. Two such labels coincide with
probability zero off their countable set of common atoms, by
conditioning on one of them. Take the union of these atom sets over
all pairs from different blocks. Delete all positions whose labels
belong to this countable union, and all distinguished constants.
The deleted coordinates have only countably many possible values,
since a fixed label has finitely many branches. Almost surely the
remaining labels do not occur across blocks. Apply the preceding
support bound for this restricted class of representations,
then take the countable union over deletions and translations.
This proves \eqref{eq:coreblock}.

\subsection{The individual pieces}

For a source of length at least two, its $i$th output is constant
during each block of type (ii) assigned to that coordinate once
the first $m_h$ digits are specified. Thus $2^{m_h}$ intervals of
length $O((1+n_h)2^{-n_h})$ suffice on a subsequence, giving
dimension zero. For a singleton $(v_1^a)$, \eqref{eq:recover}
forces $f^a_1(z)=[z]/v^a_1$. At the steps of type (iii),
$2^{m_h}[z]$ is within $2^{-h}$ of an integer for every $z$.
Hence at the real frequencies $2^{m_h}v^a_1/\rho_a$ the transform
of any probability on that piece tends to one. This proves
Proposition~\ref{prop:core}(iii), completing its proof.

\section{Inserting the prescribed Fourier dimensions}\label{sec:fourier}

We need the auxiliary sets to have small upper box dimension so
that their effect on every mixed sum can be bounded on the
scales chosen in Section~\ref{sec:sources}.

\begin{lemma}\label{lem:salem}
For $0\le f\le1$ there is a compact set $P\subset[0,1]$ of upper
box dimension at most $f$ with a probability $\gamma$ of support
$P$ and $\wh\gamma(\xi)=o(|\xi|^{-f/2})$. For $f=0$ we can require
$o(\Psi(|\xi|))$ with $\Psi$ as in Theorem~\ref{thm:color}.
\end{lemma}
\begin{proof}
For $f=1$ use a smooth probability density positive on $(0,1)$
and zero off $[0,1]$. For $f<1$ we give the short random
construction, including the small extra growth needed for little $o$.

Choose integers $a_0=0$, $a_{n+1}-a_n\in\{0,1\}$, with
$a_n=fn+o(n)$ and $a_n-fn\ge\sqrt n$ for all large $n$.
For $f=0$, assume $\Psi\le1$ by replacing it with its minimum
with one, and require also
\begin{equation}\label{eq:extra}
        a_n\ge\sqrt n+3\log(1/\Psi(2^{2n})).
\end{equation}
Such choices are possible. For instance, take the nondecreasing
target $g_n=fn+2\sqrt n$, adding $3\log(1/\Psi(2^{2n}))$ in
the zero case. Take the ceiling of
$\sup_{l\ge n}(g_l-l+n)$, capped at $n$.
This is nondecreasing with increments at most one, since the
dropped term $g_n$ is at most $g_{n+1}$. The supremum is
$fn+o(n)$ by comparison with $(f+\eps)l-l+n$ for $f+\eps<1$.

At level $n$ use $2^{a_n}$ closed dyadic intervals of length
$2^{-n}$ with uniform mass on their union. When $a_n$ increases
keep both children of each interval. Otherwise keep one child of
each independently, with equal probabilities. Write $\gamma_n$ for
the level measure. The measures converge weakly since the mass of
every retained interval is conserved by its descendants. Equivalently,
use the infinite path distribution and the binary expansion map.
The limiting probability has no atoms since $a_n\to\infty$,
and its support has the asserted upper box bound.

At a step with one child per parent, write $j$ for the level $n$
integer indices of the parents. We have
\[
 \wh\gamma_{n+1}(\xi)-\wh\gamma_n(\xi)
   = H(2^{-n}\xi)\,2^{-a_n}\sum_j \epsilon_j
                     \exp(-2\pi i j2^{-n}\xi),
\]
where $\epsilon_j$ are independent signs and $H$ is the Fourier
transform of $\ind_{[0,1/2]}-\ind_{[1/2,1]}$. In particular
$|H(t)|\lesssim\min(1,1/|t|)$. The normalized sign polynomial in
the variable $2^{-n}\xi$ is periodic of period one, with derivative
$O(2^n)$. Applying the elementary exponential tail bound for sums
of signs to its real and imaginary parts on a $2^{-3n}$-net, one
can choose signs with supremum $O((1+n)2^{-a_n/2})$.
Indeed the failure probability on the net is
$O(2^{3n}\exp(-c(1+n)^2))$ for an appropriate absolute constant
in the bound. Choose signs successively, adjusting the constant
for finitely many levels.

For $0<f<1$ the differences multiplied by $(1+|\xi|)^{f/2}$
have summable suprema, bounded at large $n$ by
$O((1+n)2^{(fn-a_n)/2})$. For $f=0$ use the weight
$1/\Psi(\max(1,|\xi|))$. Up to $2^{2n}$ use \eqref{eq:extra}.
Above $2^{2n}$ use $2^n/|\xi|$ and
$1/\Psi(|\xi|)\lesssim |\xi|^{1/4}$.
Each fixed difference and the initial interval measure vanish
at infinity with the chosen weight. Summability proves the claim.
\end{proof}

\subsection{Assembling the sets}

Start with the compact $C_i$ of Proposition~\ref{prop:core}.
At each integer level $l\ge1$, take a finite $2^{-l}$-net in $C_i$
and place a translate of a positive homothetic copy of $P_i$,
of diameter at most $2^{-l}$, within $2^{-l}$ of each net point.
Here $P_i$ is from Lemma~\ref{lem:salem} with $f=f_i$.
Take the union with $C_i$. It is compact because the only possible
new limit points from levels tending to infinity belong to $C_i$.
The added copies have dense union, and each is perfect, so the
whole compact set is perfect. Affinely move each resulting set
into $[0,1]$ using a common positive scale for all colors and
a translation for each color. This is possible by the uniform
size bound in \eqref{eq:corepiece}. The common scale ensures that
all previous sums change only by similarities.
Call the final sets $K_i$.

For $f_i=0$ use the stronger envelope $\Psi_i(t^2)$ in the lemma,
so that after any fixed nonzero rescaling the required
$o(\Psi_i(|\xi|))$ still holds. For each color mix the probabilities
on all added copies with strictly positive weights summing to one.
Take the weights small enough before normalization to make the sum
of their weighted Fourier suprema finite, with the weight used
in the proof of the lemma for the desired final bound.
The resulting probability has support $K_i$ and the required decay.

Conversely, a probability with any positive power decay charges
no dimension zero set by Lemma~\ref{lem:energy}. It cannot charge
a compact piece on which no probability is Rajchman, that is,
has Fourier transform tending to zero. Indeed restriction of a
Rajchman probability to a Borel set is Rajchman, by approximating
the indicator in $L^1$ by finite linear combinations of
exponentials on the compact support. Thus a probability with a
positive Fourier exponent on $K_i$ is concentrated on the countable
union of the added copies by Proposition~\ref{prop:core}(iii).
This union has Hausdorff dimension at most $f_i$, so the exponent
cannot exceed $f_i$. This proves the exact Fourier dimension.

\subsection{Accounting for the extra positions}

For a nonempty row $w$ fix a subset $J\subset J_w$ represented
in the original sets $C_i$, with each other position represented
in a specified added copy. We suppress the final similarities.
There are only countably many choices. For a set $E$ and a compact
$P$ we use
\begin{equation}\label{eq:prod}
                     \di(E+P)\le\di E+\ub P.
\end{equation}
Indeed each interval in a small cover of $E$ can be added to an
interval cover of $P$ at its own scale, at a cost controlled by
any exponent above $\ub P$. Thus this part of the sum has dimension
at most $\min\{1,d(w_J)+F_w(J_w\setminus J)\}$.
The identity witness on $J$ in \eqref{eq:fourrule} pays for it.
The lower bound and interval assertion follow from the original sets.
This proves Theorem~\ref{thm:color}.

For independent blocks assign representations by a Borel rule
as above. In each block condition on the assignment to the original
sets or to specified copies. All positive-probability assignments
are products of block events, so independence between blocks is
preserved. By \eqref{eq:coreblock} the law of the original part is
concentrated on a set of dimension at most
$\max_{B\in\mathcal B}d(w_{B\cap J})$, including the empty case.
Use \eqref{eq:prod} for the other positions regardless of their
dependence within blocks. For each $B$,
\[
 \begin{aligned}
  &\min\{1,d(w_{B\cap J})+F_w(J_w\setminus J)\}\\
  &\qquad\le \min\{1,d(w_B)+F_w(J_w\setminus B)\}
                    \le D(w,\mathcal B).
 \end{aligned}
\]
Here the positions of $B\setminus J$ are paid for within $B$ by
\eqref{eq:fourrule}. In using covers of images one may always
pass to Borel hulls of the same Hausdorff dimension.
Countable union gives the upper bound in \eqref{eq:min}.
For equality choose a maximizing block in \eqref{eq:blockrate}.
Use the original joint probability of Proposition~\ref{prop:core}(i)
there, and use the constructed Fourier probabilities independently
in all other positions. Lemma~\ref{lem:energy} gives the matching
lower Hausdorff dimension. This proves Theorem~\ref{thm:ind}.

\section{Zero and infinite measure at the prescribed dimensions}\label{sec:gauge}

The same method distinguishes zero from large measure at the
critical dimensions. In this section the sets have no prescribed
Fourier dimension. For each dimension $0\le s<1$ in the list,
fix a positive nondecreasing gauge $g_s$ with $g_s(t)\to0$ as
$t\downarrow0$ and
\begin{equation}\label{eq:gauge}
             \lim_{t\downarrow0}\frac{\log g_s(t)}{\log t}=s .
\end{equation}
Use the same gauge for equal dimensions. In particular one may use
$t^s$ for $s>0$. At zero one may take, for example,
$1/\log(2/t)$ for small $t$. Denote Hausdorff measure for such
a gauge by $\HH^{g_s}$.

\begin{theorem}\label{thm:gauge}
Let a countable family of nonempty colored rows have a dimension
prescription satisfying \eqref{eq:order}. Assign each row a sign,
subject to the single further rule
\begin{equation}\label{eq:sign}
  v\preceq w,\quad d(v)=d(w),\quad v\text{ has sign }+
       \quad\Longrightarrow\quad w\text{ has sign }+.
\end{equation}
There are nonempty perfect compact sets $K_i\subset[0,1]$
realizing all the prescribed dimensions with the following properties.
\begin{center}
\begin{tabular}{lcc}
\hline
Dimension & Sign $-$ & Sign $+$\\
\hline
$s<1$ & zero $\HH^{g_s}$ & infinite $\HH^{g_s}$\\
$1$ & zero length & contains an interval of positive length\\
\hline
\end{tabular}
\end{center}
Conversely these conclusions require both rules.
\end{theorem}

\begin{proof}
On the line, rescaling preserves zero and infinite gauge measure.
Indeed a dilated interval is covered by a bounded number of intervals
of the original length, and one can also dilate back. This proves
necessity without any doubling condition on the gauges.

Add the empty row with sign $-$ and dimension zero. Enlarge by the
singletons and subrows as in Section~\ref{sec:extension} with all
$f_i=0$. Give a new nonempty row sign $+$ precisely when there
is an originally prescribed positive row of the same dimension embedding in it.
Transitivity verifies \eqref{eq:sign} on the enlarged list.

Use the construction of Section~\ref{sec:sources}, with one-block
partitions only. Omit the two auxiliary types of step and run tests
also for the negative rows of dimension one. Positive rows of
dimension one require no upper test. Keep arbitrarily long free
blocks even if there are no tests. The following change in the
rates is decisive. In each test for $w$ put $s=d(w)$.
Only the source rows of surviving classes in \eqref{eq:survive}
are required to use the common digit. Give all other sources
unrestricted words. Every surviving source row $v$ embeds in $w$.
\begin{enumerate}
\item For a positive row with $s<1$ choose $0<\eta<1/h$ with
$s+2\eta<1$. Use Lemma~\ref{lem:digit} at rate $s+\eta$
and error $\eta$.
\item For a negative row with $s>0$ choose $0<\eta<1/h$ such
that $s-2\eta>0$ and
\[
               d(v)<s-2\eta
   \quad\text{for every surviving source row $v$ of sign $+$.}
\]
There are finitely many such rows in the test, and
\eqref{eq:sign} makes all their dimensions strictly smaller
than $s$. Use rate $s-2\eta$ and error $\eta$.
\item For a negative row with $s=0$, take a single zero word
for the surviving sources, which must all be negative of
dimension zero.
\end{enumerate}
The word lengths are again arbitrarily large after the constants
are fixed.

For case (ii), with starting depth $m$ fixed, the bound
\eqref{eq:cover} has $s-\eta$ in place of $s+1/h$.
Choose the word length so large that the total cost for $g_s$
is at most $2^{-h}$, using $g_1(t)=t$ here.
Indeed the cost is bounded by a fixed multiple of
\[
                (1+n) 2^{rm+(s-\eta)(n-m)}g_s(2^{-n}).
\]
In case (iii) there are at most $2^{rm}$ intervals of length
$O((1+n)2^{-n})$ if we leave the tail intervals intact. Their
total $g_0$-cost tends to zero without a rate assumption.
The constants may depend on the fixed test. Repetition and
countable union give the negative assertions. Deleting constant
positions is harmless, since a subrow of a negative row either
has smaller dimension or is itself negative at the same dimension.
A set of dimension strictly less than $s$ has zero $g_s$-measure
by \eqref{eq:gauge}. For positive rows below dimension one the
upper dimension proof is unchanged since the excess $2\eta$
tends to zero.

For every source $v$ the rate on step $h$ is at least
$d(v)-2/h$. Equation \eqref{eq:cost} and a weighted average over
the blocks prove \eqref{eq:lowercode} since the error per
bit after any fixed step $h_0$ is at most $2/h_0$ apart from
the sublinear total of the mass constants. Positive sources of
dimension one always have unrestricted words and yield intervals.

Here are the details which ensure infinite gauge measure for
every other positive source. At step $h$, each such source among
the first $h$ has a strict rate gain over its dimension $a$.
Use the rate actually assigned to that source on this step,
with rate one for unrestricted words. Choose $\delta_h>0$ so
each of these rates is at least $a+4\delta_h$. Increase the
preceding free block until its ending depth $m$ satisfies
\[
 n_{h-1}+\log C_h+h\le \delta_h m,\qquad
            g_a(2^{-N})\ge 2^{-(a+\delta_h)N}\quad (N\ge m)
\]
for all the indicated dimensions. This is possible by
\eqref{eq:gauge}. For $m\le N\le m_{h+1}$, count only the last
free block, the step itself up to $N$, and any following free
digits up to $N$. The largest mass of a prefix of length $N$
is at most
\[
         2^{-(a+4\delta_h)N+n_{h-1}+\log C_h}
                       \le 2^{-h} g_a(2^{-N}).
\]
An interval with length between $2^{-N}$ and $2^{1-N}$
meets at most four such cylinders. Thus interval mass divided by
the gauge tends uniformly to zero. The mass distribution argument
gives infinite gauge measure of the parameter set and hence of
the sum by \eqref{eq:recover}. If there are finitely many steps,
one can repeat a free step for this estimate.

Finally choose every default $p_i^a=1/(r_a v_i^a)$.
In every prefix there are arbitrarily late free blocks ending at
more than twice their starting depth. Changing the first bit of
such a block and keeping the rest of the block fixed changes any
one coordinate by more than the possible difference of the tails.
Each compact piece is therefore perfect. The only extra point
in each union is zero, which may be deleted if isolated. The
lower bounds use the pieces alone. A final common rescaling and
translations give sets in $[0,1]$.
\end{proof}

\subsection{An application to projections of a square}

For a countable set of nonzero slopes, assign to each slope $t$ a
dimension $b_t\in[0,1]$ and one of the two signs of Theorem~\ref{thm:gauge}.
Require the data to agree at reciprocals. Fix also $0\le a\le1$ with $a\le b_t$ for all these slopes.
There is one perfect compact $K$ of dimension $a$ giving all these
dimensions and signs for $K+tK$. To see this, mark the singleton
of dimension $a$ negative. The only witnesses between slopes are
the identifications already noted in Example~\ref{ex:slopes}.
Orthogonal projection of $K\times K$ onto the line spanned by
$(1,t)$ differs from $K+tK$ by a similarity, so the conclusion
applies to those projections too.

For instance, we may take $a=0$ and give all listed projections
dimension one, with any reciprocal-invariant choice between zero
length and containing an interval. We may instead give them all
the same dimension $0<s<1$ and choose independently on the
reciprocal classes between zero and infinite $\HH^s$-measure.
The construction makes these choices on one fixed square in
each of the two examples.

\par\bigskip
\phantomsection\addcontentsline{toc}{section}{References}
\par\medskip\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/046a300015f81fab80bb1286d989c0f4fc5ae1d5/linear-sums}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/046a300015f81fab80bb1286d989c0f4fc5ae1d5/linear-sums/Routes.lean}{Formal statements}}\par

\end{document}